\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,mathtools}
\usepackage[unicode,hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}

\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}

\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\DeclareMathOperator{\tr}{tr}

\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\Hom}{Hom}

\allowdisplaybreaks[1]
\title[Stable polynomials under external fields]{Bernoulli integral representations and sharp covariance bounds for real stable polynomials}
\author{Eren Ercan}
\thanks{\textit{Email address:} \texttt{eren321@gmail.com}}
\subjclass[2020]{Primary 15A45, 26D15; Secondary 60E15, 47A64, 11G50}
\keywords{Saddlepoint approximation, cumulants, Bernoulli mixtures, Stable polynomial, strongly Rayleigh measure, covariance, positive map, Brascamp--Lieb inequality, height pairing}
\date{}
\hypersetup{pdftitle={Bernoulli integral representations and sharp covariance bounds for real stable polynomials},pdfauthor={Eren Ercan}}
\begin{document}
\begin{abstract}
Along every normalized field direction the log partition function of a homogeneous real stable probability generating polynomial is a positive integral of Bernoulli log transforms up to a linear term. We obtain simultaneous cumulant bounds at every tilt and a saddlepoint formula for testing with sharp quadratic relative error in the field oscillation when the tilted variance is at least one. For a homogeneous real stable probability generating polynomial we prove that an external field of oscillation $d$ changes the entire covariance matrix by factors between $e^{-d}$ and $e^d$ in the positive semidefinite order. Both bounds are sharp. We obtain a Bennett inequality with the true variance for every strongly Rayleigh law. For bounded field oscillation, one variance characterizes mutual contiguity and asymptotic separation. For positive unital maps we determine the optimal trace-variance bounds on the log determinant deficit. They remain optimal for rank-one geometric Brascamp--Lieb data. Applications include stability modulo the commutant, comparison along geodesics and a gap formula from twisted central orders.
\end{abstract}
\maketitle

\section{The two constants}

For a positive definite matrix $A$ put $H=\log A$. Measuring the error of a determinant inequality in the variable $H$ separates a change of scale from a change of shape. For example, if $A_{jj}$ are the diagonal blocks in an orthogonal decomposition with projections $P_j$, then
\[
 \log\frac{\prod_j\det A_{jj}}{\det A}
 \ \ge\ \frac{d-1+e^{-d}}{d^2}
             \sum_{i\ne j}\|P_i H P_j\|_F^2,\qquad
 d=\log\big(\|A\|_{\rm op}\|A^{-1}\|_{\rm op}\big).
\]
Even for scalar blocks the coefficient is best possible as a function of $d$ alone. We prove this and the reverse estimate in a common form. All traces are unnormalised, and $\|\cdot\|_F$ is the Hilbert--Schmidt norm.

\begin{theorem}\label{main}
Let $\Phi:M_n(\C)\to M_m(\C)$ be positive and unital. For Hermitian $H$ let $d=\lambda_{\max}(H)-\lambda_{\min}(H)$, and put
\[
 V_\Phi(H)=\tr\big[\Phi(H^2)-\Phi(H)^2\big],
 \qquad b(t)=\int_0^1 (1-u)e^{ut}\,du .
\]
Then
\begin{equation}\label{bound}
 b(-d)V_\Phi(H)
 \le \log\det\Phi(e^H)-\tr\Phi(H)
 \le b(d)V_\Phi(H).
\end{equation}
Here $b(t)=(e^t-1-t)/t^2$ for $t\ne0$. The same bounds hold on real symmetric matrices. If $d>0$, equality on either side is equivalent to $V_\Phi(H)=0$. Both constants are optimal in every prescribed positive diameter, allowing the dimensions to vary.
\end{theorem}

The qualitative inequality follows from concavity of the operator logarithm, as in the Jensen inequalities of Davis and Choi \cite{D,C}. The corresponding determinant inequality for projection families is part of geometric Brascamp--Lieb theory \cite{B}. The bounds in \eqref{bound} track the variance in the original metric. In particular their lower coefficient decays as $1/d$ even for highly singular limits.

\section{Motion of a subspace}

Write $H=\sum_i h_i E_i$ with distinct $h_i$. The map $U:x\mapsto(\Phi(E_i)^{1/2}x)_i$ is an isometry. On the target direct sum take $K=\bigoplus_i h_i I_m$. Then $\Phi(g(H))=U^*g(K)U$ for every scalar function $g$ on the spectrum. This dilation needs only positivity on the algebra generated by $H$.

\begin{lemma}\label{motion}
For any isometry $U$, self-adjoint $K$ of spectral diameter at most $d$, and $f(t)=\log\det(U^* e^{tK} U)$, one has
\[
 f''(t)\ge0,\qquad |f'''(t)|\le d f''(t).
\]
If $f''(t)>0$, the second inequality is strict.
\end{lemma}
\begin{proof}
Set $Y=e^{tK/2}U$, $P=Y(Y^*Y)^{-1}Y^*$, and $Q=I-P$. Differentiation gives
\[
 P'=\tfrac12(QKP+PKQ),\qquad
 f'=\tr(PK),\qquad f''=\tr(PKQK).
\]
At the time of evaluation decompose $K$ along $P,Q$ as
$\left(\begin{smallmatrix}A&B^*\\B&C\end{smallmatrix}\right)$.
Thus $f''=\|B\|_F^2$. Using $Q'=-P'$ gives
\[
 f'''=\tr(P'K^2)-2\tr(P'KPK)
      =\tr(CBB^*)-\tr(AB^*B).
\]
The two traces on the right are between $\lambda_{\min}(K)\|B\|_F^2$ and $\lambda_{\max}(K)\|B\|_F^2$. Attaining opposite endpoints would place the range of $B^*$ in an extreme eigenspace of the compression $A$. A vector attaining that extreme Rayleigh quotient for $K$ is an eigenvector of $K$ and lies in $\ker B$. Hence this is impossible for $B\ne0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
The final one-variable integration is the modified self-concordance estimate used by Bach \cite{Bach}. In the dilation above, $f(0)=0$, $f'(0)=\tr\Phi(H)$ and $f''(0)=V_\Phi(H)$. Integrate
$e^{-td}f''(0)\le f''(t)\le e^{td}f''(0)$ for $0\le t\le1$ with weight $1-t$. Strictness follows from Lemma~\ref{motion}. A scalar compression assigning probabilities $1-\varepsilon,\varepsilon$ to $0,\pm d$ has ratio
\[
 \frac{\log(1+\varepsilon(e^{\pm d}-1))\mp\varepsilon d}
      {\varepsilon(1-\varepsilon)d^2}
 \ \longrightarrow\ b(\pm d).
\]
\end{proof}

The calculation also controls increments with unrelated initial and final metrics. For $A,B>0$ put $H=\log(A^{-1/2}BA^{-1/2})$ and
$\Psi(X)=\Phi(A)^{-1/2}\Phi(A^{1/2}XA^{1/2})\Phi(A)^{-1/2}$.
Then \eqref{bound} controls
\[
 \log\frac{\det\Phi(B)}{\det\Phi(A)}-\tr\Psi(H)
\]
by $V_\Psi(H)$ and the logarithmic diameter of the relative matrix. More generally let $A_t=A^{1/2}e^{tH}A^{1/2}$ and $g(t)=\log\det\Phi(A_t)$. For $0<\theta<1$ put
\[
 b_\theta(t)=\frac{(1-\theta)+\theta e^t-e^{\theta t}}{t^2},
 \qquad b_\theta(0)=\theta(1-\theta)/2 .
\]
\begin{corollary}\label{result:3}
The quantity $(1-\theta)g(0)+\theta g(1)-g(\theta)$ lies between $b_\theta(-d)V_\Psi(H)$ and $b_\theta(d)V_\Psi(H)$, with optimal constants.
\end{corollary}
\begin{proof}
The interpolation error integrates $g''(u)$ against $\min\{u(1-\theta),\theta(1-u)\}$. Apply Lemma~\ref{motion} to $\Psi$ and integrate the exponentials. The two scalar examples above with $A=I$ prove optimality.
\end{proof}

\section{Sharp covariance comparison under external fields}

The differential estimate has a mixed form. It controls the curvature in any direction when the external field moves in a possibly different direction. Let $p$ be a nonzero homogeneous real polynomial with nonnegative coefficients, stable in the sense that it does not vanish when all arguments have positive imaginary part. Set
\[
 f(x)=\log p(e^{x_1},\ldots,e^{x_n}),\qquad
 \Sigma(x)=\nabla^2 f(x),\qquad
 \operatorname{osc} h=\max_i h_i-\min_i h_i .
\]
Equivalently, $\Sigma(x)$ is the covariance of the exponent vector $Z$ when a monomial of $p$ is chosen with probability proportional to its contribution at $e^x$. This includes homogeneous strongly Rayleigh laws in the multiaffine case \cite{BBL}.

\begin{theorem}\label{mixed}
For arbitrary real vectors $x,h,g$ one has
\begin{align}
 |D^3 f(x)[h,g,g]| &\le (\operatorname{osc} h)\,g^t\Sigma(x)g,\label{third}\\
 e^{-\operatorname{osc} h}\Sigma(x)&\preceq\Sigma(x+h)
                    \preceq e^{\operatorname{osc} h}\Sigma(x).\label{move}
\end{align}
The factors are sharp even for two variables and degree one. For nonhomogeneous real stable polynomials with nonnegative coefficients, replace $\operatorname{osc}h$ by the range of $h_1,\ldots,h_n,0$.
\end{theorem}

\begin{proof}
Absorb $e^x$ into the variables, so the calculation is at $x=0$. Write $r_i=\partial_i\log p$ as a rational function, and use the notation $a_i=r_i(\mathbf1)$, $H_i(u)=Dr_i(\mathbf1)[u]$ and $T_i(u,v)=D^2r_i(\mathbf1)[u,v]$. Powers of vectors are coordinatewise. We show that both
\begin{align*}
 A_i&=a_i g_i^2+2g_iH_i(g)+\tfrac12 T_i(g,g),\\
 B_i&=-H_i(g^2)-\tfrac12 T_i(g,g)
\end{align*}
are nonnegative, without assuming a determinant representation.

For $\Im z>0$, $r_i(z\mathbf1-g)$ has nonpositive imaginary part. Indeed, freeze all the other coordinates and take the logarithmic derivative of a polynomial whose roots lie in the closed lower half-plane. This real rational function tends to zero at infinity. Hence it is a sum of terms $w/(z-\lambda)$ with $\lambda$ real and $w\ge0$. To check this, reflection excludes nonreal poles and the sign on small upper semicircles forces every pole to be simple with positive residue. By homogeneity its expansion at infinity begins
\[
 a_i/z-H_i(g)/z^2+T_i(g,g)/(2z^3).
\]
Thus $A_i=\sum w(g_i-\lambda)^2$. In the other direction
$r_i((z\mathbf1-g)^{-1})$ has nonnegative imaginary part because every reciprocal lies below the axis. Here inversion is coordinatewise. Its expansion begins
\[
 z a_i+H_i(g)+\big(H_i(g^2)+T_i(g,g)/2\big)/z.
\]
All simple pole residues are nonpositive by the same argument. The coefficient of $1/z$ is their sum, proving $B_i\ge0$.

Twice differentiating $\partial_i f$ along $g$ gives $A_i-B_i$. Moreover, Euler's identity $\sum y_i r_i(y)=\deg p$ differentiated twice along $g$ gives $\sum T_i(g,g)=-2\sum g_iH_i(g)$. Consequently
\[
 \sum_i A_i=\sum_i B_i=\sum_i(a_i g_i^2+g_iH_i(g))=g^t\Sigma(0)g,
\]
where equality of the first two sums also follows from $f(x+t\mathbf1)=f(x)+t\deg p$. The difference of two positive measures of equal mass paired with $h$ proves \eqref{third}. Integration along the segment gives \eqref{move} even when the variance is zero. For $p(y)=y_1+\varepsilon y_2$ and $h=(0,\pm d)$ the variance ratio for $g=(0,1)$ tends to $e^{\pm d}$ at zero as $\varepsilon\downarrow0$. Homogenization preserves stability for nonnegative coefficients \cite{BBL}. Give the additional variable field and test coordinate zero.
\end{proof}

\begin{corollary}[Bennett inequality with the true variance]\label{bennett}
Write $Y=g^t(Z-\E Z)$, $V=\operatorname{Var}Y>0$, $d=\operatorname{osc}g$, including zero in the range for a nonhomogeneous law. For $s\ge0$,
\[
 b(-sd)s^2V\le \log\E e^{sY}\le b(sd)s^2V .
\]
The two log-Laplace factors are optimal. For $u>0$ and either sign,
\[
 \Pr(\pm Y\ge u)\le
 \exp\left\{-\frac V{d^2}\big((1+y)\log(1+y)-y\big)\right\},
 \qquad y=du/V .
\]
\end{corollary}
\begin{proof}
Integrate \eqref{move} twice along $sg$ and use the degree-one limits in Theorem~\ref{main}. The exponential Markov inequality at $s=d^{-1}\log(1+du/V)$ gives the tail estimate.
\end{proof}

For a concrete instance take $p(y)=\det\sum_i y_i E_i$ where $E_i\ge0$ and $\sum E_i=I$. Its coefficients are nonnegative by expanding the Gram determinant of concatenated square roots. The imaginary part of the pencil is positive definite in the upper half-planes, proving stability. With $E_i$ the images of the spectral projections in Theorem~\ref{main}, the variance is precisely $V_\Phi(H)$. For rank-one $E_i$ this also bounds all linear statistics of a projection determinantal process. On the edges of a connected weighted graph take the reduced incidence columns scaled by square roots of conductances, and whiten their row Gram matrix to the identity. The squared maximal minors then give the weighted spanning-tree law by the matrix-tree theorem. Thus changing every conductance by a factor in $[a,b]$, $0<a\le b$, changes the variance of \emph{every} edge cost by a factor in $[a/b,b/a]$, independent of graph size.

\section{Testing a change of weights}

The same quadratic form gives a criterion for distinguishing two laws, even when the number of variables and the degree both diverge. Write $P$ and $Q$ for the laws at $x$ and $x+h$ in Theorem~\ref{mixed}, $V=h^t\Sigma(x)h$, $d=\operatorname{osc}h$ with the same convention about zero, and $\mathcal A(P,Q)=\sum_z\sqrt{P(z)Q(z)}$. We use total variation distance in $[0,1]$. Write $\Phi_0$ for the standard normal distribution function.

\begin{theorem}\label{testing}
Put $a(t)=(e^{t/2}-1)^2/(2t^2)$ with $a(0)=1/8$. Then
\begin{align*}
 a(-d)V&\le -\log\mathcal A(P,Q)\le a(d)V,\\
 1-e^{-a(-d)V}&\le\|P-Q\|_{\rm TV}
       \le\sqrt{1-e^{-2a(d)V}}.
\end{align*}
Both affinity constants are optimal. For any sequence of such pairs with $d$ bounded, we have the following equivalences.
\begin{enumerate}
\item $\|P-Q\|_{\rm TV}\to0$ if and only if $V\to0$.
\item $\|P-Q\|_{\rm TV}\to1$ if and only if $V\to\infty$.
\item The sequences are mutually contiguous if and only if $V=O(1)$.
\end{enumerate}
If $d\to0$ and $V\to\sigma^2<\infty$, then under $P$,
\[
 \log\frac{Q(Z)}{P(Z)}\ \Longrightarrow\
 N(-\sigma^2/2,\sigma^2),\qquad
 \|P-Q\|_{\rm TV}\ \longrightarrow\ 2\Phi_0(\sigma/2)-1.
\]
\end{theorem}

\begin{proof}
Set $F(t)=f(x+th)$. The negative logarithm of affinity is
$(F(0)+F(1))/2-F(1/2)$. Integrating the bounds on $F''$ in
\eqref{move} against the interpolation kernel gives the first line,
with sharpness from the two-variable example of Theorem~\ref{mixed}.
For the second, use $\min(P,Q)\le\sqrt{PQ}$ pointwise and apply
Cauchy--Schwarz to the difference of squares of the square roots.
This proves the first two equivalences.

Put $L=Q(Z)/P(Z)$. The logarithm of $\E_P L^2$ is
$F(2)-2F(1)+F(0)$, the integral of $F''(s+t)$ on the unit square.
Similarly $\log\E_Q L^{-2}=F(-1)-2F(0)+F(1)$. Both are at most
$e^{2d}V$. Bounded second moments transfer vanishing event probabilities
in either direction by Cauchy--Schwarz. If $V$ is unbounded, pass to a
subsequence with distance tending to one. The sets where $Q>P$ on
that subsequence, extended by empty sets at other indices, contradict
contiguity.

Finally $F''(t)\to\sigma^2$ uniformly on compact real intervals by
\eqref{move}. Thus
\[
 \log\E_P L^t=F(t)-F(0)-t(F(1)-F(0))
       \longrightarrow (t^2-t)\sigma^2/2 .
\]
Convergence of moment generating functions gives the Gaussian limit.
Applying the bounded continuous function $w\mapsto(1-e^w)_+$ gives
the stated distance by integration.
\end{proof}

For spanning trees let $B$ be the reduced weighted incidence matrix
above and $K=B^t(BB^t)^{-1}B$. Taking two derivatives of the logarithm
of the tree determinant and using $K^2=K$ gives
\[
 \Sigma=\operatorname{diag}(K_{ee})- (K_{ef}^2)_{e,f},\qquad
 V=\tfrac12\sum_{e,f}K_{ef}^2(h_e-h_f)^2 .
\]
One projection at the original conductances therefore gives all three
tests. The invisible changes of weights are exactly those for which
$h$ is constant on each cycle. Indeed $V=0$ means all trees have
the same total $h$-cost. Extend a cycle with one edge removed to
a tree and exchange the missing edge with any other edge of that
cycle. This proves necessity. Conversely any two trees are connected
by such exchanges, adding one desired edge at a time and deleting
an undesired one on the resulting cycle.

\section{Bernoulli integral representation and sharp cumulant bounds}

Normalize a field direction $h$ to $0\le h_i\le1$ by translation and scaling in the homogeneous model. For an inhomogeneous polynomial include the homogenizing variable before this normalization. Write $F(t)=f(x+th)$ and $Y=h^tZ$. The following representation uses a positive real measure. Its mass need not be an integer.

\begin{theorem}\label{logistic}
There is a unique finite positive measure $\nu$ on $(0,1)$ such that
\[
 F(t)-F(0)=t\min Y+
       \int_{(0,1)}\log(1-u+ue^t)\,d\nu(u),\qquad t\in\R .
\]
Here the extrema are over the support, and $\nu(0,1)=\max Y-\min Y$.
Equivalently $F''$ is a positive mixture of translates of the standard logistic density. Under an additional field $sh$, the mixing law is pushed forward by $u\mapsto ue^s/(1-u+ue^s)$.
\end{theorem}
\begin{proof}
Put $y_i=e^{x_i}w^{h_i}$ using the principal branch in the slit plane. If $0<\arg w<\pi$, the arguments of all $y_i$ lie in an interval of length less than $\pi$. By homogeneity a common rotation into the open upper half-plane proves $p(y)\ne0$. Consider
\[
 A(w)=\sum_i h_i y_i\,\partial_i\log p(y).
\]
It is holomorphic on the slit plane and agrees with $F'(\log w)$ on the positive axis. We prove it is a Pick function. Write $h$ as a nonnegative combination of indicators of upper level sets. For such a set $S$, multiply the $y_i$ in $S$ by $z$ and call the resulting polynomial in $z$ simply $q$. For $-\pi<\arg z<0$ the rotated arguments still have total spread less than $\pi$. Indeed each difference of a selected and unselected argument was in $[0,\pi)$ and has decreased by less than $\pi$. Thus all roots of $q$ are in the closed upper half-plane. Now
\[
 \sum_{i\in S} y_i\partial_i\log p(y)
       =q'(1)/q(1)=\sum_{q(\zeta)=0}(1-\zeta)^{-1}
\]
has nonnegative imaginary part. Summation proves the claim.

On the positive axis $A$ is increasing with limits $\min Y,\max Y$. The complete Bernstein representation \cite[Theorem~6.2]{SSV} gives
$A(w)=\min Y+\int w/(w+r)\,d\mu(r)$, with unique positive measure on $(0,\infty)$. The linear term vanishes by boundedness and monotone convergence gives the mass. Substitute $u=(1+r)^{-1}$ and integrate. Differentiation and the change of base point prove the rest.
\end{proof}

For a zero-one field this reduces to the classical factorization into Bernoulli trials by real rootedness. For arbitrary real costs it is the \emph{logarithm} of the transform that decomposes. The result gives all orders of a computable hierarchy of bounds from one reference field.

\begin{theorem}\label{cumulantquad}
Suppose $V=F''(0)>0$. The cumulants of orders $2,\ldots,2m+1$ determine a common lower and upper bound for the centered log moment generating function $K(t)$ at \emph{every} real $t$. More precisely, let $G_m$ and $L_{m+1}$ denote the Gaussian and endpoint Gauss--Lobatto quadratures for the probability measure $d\omega=u(1-u)d\nu/V$. Then
\[
 V G_m(\psi_t)\le K(t)\le V L_{m+1}(\psi_t),\qquad
 \psi_t(u)=\frac{\log(1+u(e^t-1))-ut}{u(1-u)} .
\]
Use continuous endpoint values. These bounds are optimal over probability measures on $[0,1]$ with the given moments. For $m=1$ put $a=(1-F'''(0)/V)/2$. The lower answer is $V\psi_t(a)$ and the upper is
\[
 V\{(1-a)(e^t-1-t)+a(e^{-t}-1+t)\}.
\]
For $m\ge1$ the difference of the two bounds is at most
\[
 Vt^2\sum_{j\ge 2m}(j+1)\tanh^j(|t|/2).
\]
\end{theorem}
\begin{proof}
The identity $K(t)=V\int\psi_t\,d\omega$ follows from Theorem~\ref{logistic}. The coefficient of $t^j/j!$ in $\psi_t$ for $j\ge2$ is a polynomial of degree $j-2$ with leading coefficient $(-1)^{j}(j-1)!$, by the logarithmic series. Hence we know all moments through $2m-1$. Moreover
\[
 \psi_t(u)=t^2\int_0^1
 \frac{(1-r)e^{rt}}{(1+u(e^{rt}-1))^2}\,dr .
\]
Every even derivative in $u$ is nonnegative. For clarity, take the roots of the monic orthogonal polynomial of degree $m$ for $\omega$ as the Gaussian nodes. For Lobatto take the endpoints and the analogous $m-1$ roots for $u(1-u)\omega$. If $\omega$ has fewer than $m$ support points, the squared annihilating polynomial determines the law uniquely and both rules reduce to it. Otherwise the roots are simple and interior by the sign-change argument, including when the polynomial vanishes on the whole support. Polynomial division by the respective nodal polynomials gives integration through degree $2m-1$ by interpolation. Positivity follows by testing squared cardinal polynomials for the Gaussian rule, and for Lobatto by testing the squared interior cardinal polynomials times $u(1-u)$ and the squared interior nodal polynomial times $u$ or $1-u$.

Hermite interpolation at doubled Gaussian nodes gives a lower polynomial since the error has the sign of a square. Doubling only the interior Lobatto nodes gives an upper polynomial since $u(u-1)\le0$. Integration proves the bounds, attained by the quadratures in the moment problem on $[0,1]$. Endpoint masses here correspond to limits of the normalized kernels. Finally expand the integrand about $u=1/2$. The geometric derivative series has argument of modulus at most $\tanh(|t|/2)$ and prefactor $1/\cosh^2(rt/2)\le1$. Truncation after degree $2m-1$ and the triangle inequality give the displayed estimate.
\end{proof}

\section{Relative accuracy for testing at arbitrary information}

A Gaussian approximation in absolute error does not resolve an exponentially small testing error. Let $h$ now have arbitrary oscillation $d>0$, set $F(t)=f(x+th)$ and assume $V=F''(0)>0$. For the laws $P,Q$ at fields $x,x+h$, respectively, choose the unique $s\in(0,1)$ with $F'(s)=F(1)-F(0)$. Put
\[
 C=(1-s)F(0)+sF(1)-F(s),\quad \sigma^2=F''(s),\quad
 M(v)=e^{v^2/2}\Phi_0(-v),
\]
where $\Phi_0$ is the standard normal distribution function.
\begin{theorem}\label{relative}
Uniformly in the degree, the field and the variance,
\[
 \left|\frac{1-\|P-Q\|_{\rm TV}}
 {e^{-C}\{M(s\sigma)+M((1-s)\sigma)\}}-1\right|\le C_0d
\]
for an absolute constant $C_0$. Here total variation is half the mass norm.
\end{theorem}
\begin{proof}
Under the field $x+sh$, $W=h^t Z-F'(s)$ has mean zero and variance $\sigma^2$. Changing measure on the two half-lines shows that the numerator is
$e^{-C}\E\min(e^{-sW},e^{(1-s)W})$. The Gaussian expectation equals the sum of the two $M$ terms, bounded below by $c/(1+\sigma)$ by integrating near zero.

For $\sigma\ge1$, the sector central limit theorem of Michelen and Sahasrabudhe \cite{MSclt} gives Kolmogorov error at most $C_1d/\sigma$. Indeed after a common translation approximate the field by nonnegative multiples of $1/N$ with largest integer coefficient $k_N$. The generating polynomial for the integer statistic is zero-free for $|\arg z|<\pi/k_N$ by common rotation. Apply their bound and pass to the limit, using continuity of the normal distribution. The test has total variation two, which suffices in this range.

For $\sigma<1$ we use a Lipschitz bound. Theorem~\ref{logistic} at the tilted law with field divided by $d$ gives, for real $u$ and $|du|\le1$,
\[
 \left|\log\E e^{iuW}+\sigma^2u^2/2\right|
 \le C_2 d\sigma^2 |u|^3.
\]
Indeed the Bernoulli log transform at argument $iz$ has third derivative bounded by $C u_0(1-u_0)$ for success probability $u_0$ and $|z|\le1$, since the denominator has modulus at least $\cos(1/2)$. Integrate the Taylor remainder. Thus on $|u|\le c/d$ the characteristic function differs from the normal one by at most $C_3 d\sigma^2 |u|^3 e^{-\sigma^2u^2/4}$. The Fourier transform of the test is $1/((s+iu)(1-s-iu))$ up to the sign convention and has modulus at most $1/u^2$. Fourier inversion gives absolute error $O(d)$ by integration, bounding the difference by two beyond $c/d$. This proves the result.
\end{proof}

\subsection{Quadratic relative accuracy and the lattice obstruction}

The cusp in the testing loss and the skewness of the tilted statistic contribute on different scales. At the optimizing tilt the first skewness correction pairs only with a small odd component of the loss. This improves the relative error by a full power of the field oscillation at large information.

\begin{theorem}\label{quadraticrelative}
Write $\mathcal R$ for the ratio inside Theorem~\ref{relative}, before subtracting one. Uniformly for $0<d\le d_0$ with $d_0$ an absolute constant,
\[
 |\mathcal R-1|\le C_4\min\{\sigma,\ d^2(1+\sigma)/\sigma\}.
\]
In particular the relative error is $O(d^2)$ for $\sigma\ge1$. Both branches have optimal order. For a binomial family with even degree tending to infinity and $d\to0$, the error is bounded below by an absolute positive multiple of $d^2(1+\sigma)/\sigma$, with no restriction on the limit of $\sigma$.
\end{theorem}

\begin{proof}
Use the tilted $W$ above, let $G\sim N(0,\sigma^2)$ and write
\[
 T(w)=\min\{e^{-sw},e^{(1-s)w}\},\qquad
 \mathcal R=\E T(W)/\E T(G).
\]
Here and below $\lesssim$ hides an absolute constant. We have
$|s-1/2|\lesssim d$. Indeed $\int_0^1(F'(t)-F'(s))\,dt=0$, and
$F''(v)/\sigma^2=1+O(d)$ on the segment by \eqref{move}. Thus
$1/4\le s\le3/4$ for small $d_0$, and $\E T(G)\asymp(1+\sigma)^{-1}$
by direct integration. Lipschitz continuity gives $|\mathcal R-1|\lesssim\sigma$
for $\sigma\le1$. We prove the absolute expectation error $O(d^2/\sigma)$
for all $\sigma$.

Put $\phi(u)=\E e^{iuW}$ and $\kappa_3=\E W^3$. For $|u|\le c/d$,
with a sufficiently small absolute $c>0$, we have
\begin{align}
 |\phi(u)|&\le e^{-\sigma^2u^2/4}, \label{locphi}\\
 \big|\phi(u)-e^{-\sigma^2u^2/2}(1+\kappa_3(iu)^3/6)\big|
 &\lesssim d^2(\sigma^2u^4+\sigma^4u^6)e^{-\sigma^2u^2/4}.
 \label{locfour}
\end{align}
In fact $|\kappa_3|\le d\sigma^2$ by \eqref{third}. In Theorem~\ref{logistic}
applied at the tilt with normalized direction, the fourth derivative of
$\log(1-v+ve^z)$ is bounded by a constant times $v(1-v)$ on $z\in i[-1,1]$.
This follows by differentiating $v(1-v)e^z/(1-v+ve^z)^2$ twice.
The representation extends there by analytic continuation from zero,
with the logarithms continued from zero. Since the integral of $v(1-v)$
is $\sigma^2/d^2$, the log characteristic function has fourth order
remainder $O(d^2\sigma^2 u^4)$ after the cubic term. Exponentiate,
using $|e^{ib}-1-ib|\le b^2/2$ for real $b$, to obtain both estimates.

We first remove high frequencies at a cost controlled by local mass.
For $X=W$ or $G$, \eqref{locphi} gives
\[
 \sup_z\Pr(|X-z|\le r)\lesssim (r+d)/\sigma,\qquad r>0.
\]
Indeed majorize the indicator by a constant times
$\operatorname{sinc}^2(a(X-z)/(r+d))$, with $\operatorname{sinc}(v)=\sin(v)/v$
and $0<4a<c$ fixed small. Its Fourier transform as a function of $X$
is bounded by $O(r+d)$ and supported on $|u|\le2a/(r+d)$, by convolution
of two interval indicators. Integrate \eqref{locphi} there.
The distributional second derivative $T''$ is a positive density of
mass one minus a unit point mass at zero. Hence
\[
 \big|\E[T(X+r)+T(X-r)-2T(X)]\big|
 \le\int \E(r-|X-z|)_+\,d|T''|(z)\lesssim r(r+d)/\sigma .
\]
Let $U$ be independent with probability density proportional to
$\operatorname{sinc}^4(au)$. It is symmetric with finite second moment
and characteristic function supported on $[-4a,4a]$. Averaging the last
bound at $r=d|U|$ changes each expectation on replacing $X$ by $X+dU$
by at most $O(d^2/\sigma)$.

It remains to compare the smoothed expectations by Fourier inversion.
For the convention $e^{-iuw}$,
\[
 \widehat T(u)=\frac1{(s+iu)(1-s-iu)},\qquad
 |\widehat T(u)|\lesssim\frac1{1+u^2},\quad
 |\Im\widehat T(u)|\lesssim\frac{d|u|}{(1+u^2)^2}.
\]
The second bound uses $|1-2s|\lesssim d$. The smoothing multiplier
is real, even, bounded by one and vanishes outside the range of
\eqref{locfour}. Only the imaginary part of $\widehat T$ pairs with
the cubic term. The integral of the error is therefore bounded by a
constant times
\[
 d^2\int_{\R} e^{-\sigma^2u^2/4}
 \left(\frac{\sigma^2u^4}{(1+u^2)^2}
       +\frac{\sigma^2u^4+\sigma^4u^6}{1+u^2}\right)du
 \lesssim d^2/\sigma,
\]
using $1/(1+u^2)\le 1/u^2$ and scaling. This proves the upper bound.

For sharpness take $p(y)=(y_1+y_2)^N$, changing the log odds of the
second coordinate from $-d/2$ to $d/2$. Then $s=1/2$,
$W=d(\operatorname{Bin}(N,1/2)-N/2)$ and $\sigma=d\sqrt N/2$.
For even $N$ the characteristic function $\cos^N(du/2)$ is nonnegative
and $\widehat T(u)=1/(u^2+1/4)$. We compare the Fourier integrals
before dividing by $2\pi$. In the central interval $|u|\le\pi/d$
the deficit against the Gaussian is at most
\[
 \frac{d^2}{\sigma}\left(\frac{\sqrt{2\pi}}{48}+o(1)\right).
\]
Indeed with $v=\sigma u$ and $\widehat T(u)\le1/u^2$ it is at most
\[
 \sigma\int_{|v|\le\pi\sqrt N/2}
 \frac{e^{-v^2/2}-\cos^N(v/\sqrt N)}{v^2}\,dv .
\]
Multiplying the integrand by $N$ gives limit $v^2e^{-v^2/2}/12$
by Taylor expansion of $\log\cos$. It is bounded by $C v^2e^{-v^2/2}$
using $0\le-\log\cos t-t^2/2\le C t^4$ for $|t|\le1$
and $N\le v^2$ outside that range. Now use $\sigma/N=d^2/(4\sigma)$.
The Gaussian integral outside the central interval is $o(d^2/\sigma)$
by the same substitution and Gaussian decay.

Retain just the two adjacent intervals centered at $\pm2\pi/d$,
each of width $2\pi/d$. In each put $u=\pm2\pi/d+v/\sigma$.
Then $\widehat T(u)/d^2$ tends pointwise to $1/(4\pi^2)$ and is
bounded by $1/\pi^2$, while the characteristic function tends to
$e^{-v^2/2}$ and is bounded by it. Together they contribute
\[
 \frac{d^2}{\sigma}\left(\frac{\sqrt{2\pi}}{2\pi^2}+o(1)\right).
\]
Since $1/(2\pi^2)>1/48$, the claimed lower bound follows on dividing
by $2\pi\E T(G)$. This includes sequences with $\sigma\to0$ and
$\sigma/d\to\infty$. For $N=1$ the two expectations are $e^{-d/4}$
and $1-\sqrt{2/\pi}\,d/4+O(d^2)$, giving order $\sigma$ at $\sigma=d/2$.
For $\sigma/d\to0$ one may instead use a single Bernoulli trial
with initial success probability tending to zero and log odds increment
$d\to0$. Its tilted success probability $q$ also tends to zero, so
$\E|W|=2dq(1-q)=o(\sigma)$, whereas
$\E T(G)=1-\sigma/\sqrt{2\pi}+O(\sigma^2)$ uniformly in $s$.
This establishes sharpness in the remaining regime.
\end{proof}

\section{Geometric data and the equality space}

Let $P_j=U_j U_j^*$ be orthogonal projections with $U_j$ isometries, and $c_j>0$ satisfy $\sum_j c_jP_j=I$. Define
\[
 \mathcal D(A)=\log\frac{\prod_j\det(U_j^* A U_j)^{c_j}}{\det A},
 \qquad
 \mathcal L X=X-\sum_j c_jP_j X P_j .
\]
The geometric Brascamp--Lieb inequality has constant one. Its evaluation on a common covariance gives the nonnegativity of $\mathcal D$. Here the quadratic form at the identity controls the whole cone.

\begin{theorem}\label{frame}
On the Hilbert space of matrices, $\mathcal L$ is positive semidefinite with kernel $\mathcal C=\{X: XP_j=P_jX\ \forall j\}$. For $H=\log A$,
\begin{align*}
 b(-d)\langle H,\mathcal L H\rangle
 &\le\mathcal D(A)\le b(d)\langle H,\mathcal L H\rangle,\\
 \langle H,\mathcal L H\rangle
 &=\tfrac12\sum_j c_j\|[H,P_j]\|_F^2 .
\end{align*}
Both coefficients are optimal even for an orthonormal basis of lines. If $\gamma$ is the least positive eigenvalue of $\mathcal L$, then
\[
 \mathcal D(A)\ge b(-d)\gamma\inf_{K=K^*\in\mathcal C}\|H-K\|_F^2 .
\]
When $\mathcal L=0$ the deficit vanishes identically.
\end{theorem}
\begin{proof}
Expansion of the commutators gives the quadratic form, also for general $X$ in place of $H$. Sum \eqref{bound} for the compressions with weights $c_j$, and apply the spectral theorem. To obtain both limits let $P_j$ be the coordinate lines and $H=\pm d uu^*$, $u=n^{-1/2}(1,\ldots,1)$. Each compression gives the preceding scalar example with $\varepsilon=1/n$. In this example $\gamma=1$.
\end{proof}

For any $B$ commuting with the projections, $\mathcal D(B^{1/2} A B^{1/2})=\mathcal D(A)$ when $B>0$. Thus the theorem also applies after normalisation by any positive metric in the equality space. A useful choice is $B^{-1}$ equal to the orthogonal projection of $A$ onto $\mathcal C$. This projection is averaging over the compact unitary group generated topologically by the reflections $I-2P_j$, and so preserves positivity and invertibility.

\section{A gap from twisted central orders}

Let $K/F$ be finite Galois with group $G$, and let $A/F$ now denote a polarised abelian variety. Let $V=A(K)\otimes_\Z\R$ with its positive height metric. For subgroups $H_j\le G$ the maps $P_j=|H_j|^{-1}\sum_{g\in H_j}g$ are the projections to the point spaces of $K^{H_j}$. We give a test for the geometric condition and its stability constant with no point basis or height matrix as input.

For an irreducible complex $G$-module $\rho$, use a compatible coefficient embedding and set
\[
 m_\rho=\ord_{s=0}L_{\rm fin}(V_\ell A\otimes\rho^\vee,s),
 \qquad
 Q_{j,\rho}=\frac1{|H_j|}\sum_{h\in H_j}\rho(h).
\]
We use the homological convention of \cite[Corollaries~1.2--1.3]{OXII}. Only modules with $m_\rho>0$ are called active. Choose invariant unitary structures.

\begin{theorem}\label{arith}
The subfield data are geometric precisely when
$\sum_j c_jQ_{j,\rho}=I_\rho$ for every active $\rho$.
In this case the positive spectrum of $\mathcal L$ as a set is the union over active ordered pairs $\rho,\sigma$ of the positive spectra of
\[
 X\longmapsto X-\sum_j c_j Q_{j,\rho}X Q_{j,\sigma},
 \qquad X\in\Hom(\sigma,\rho).
\]
In particular the gap in Theorem~\ref{frame} works uniformly across all polarisations and all positive multiplicities with the same active set. For a conjugacy-invariant weighted list of subgroups the geometric test reduces to
$\sum_j c_j\dim\rho^{H_j}=\dim\rho$ on this set.
\end{theorem}

\begin{proof}
The Selmer character formula in \cite{OXII}, with finiteness of the Tate--Shafarevich group \cite[Theorem~1.1]{SF}, identifies $V_\C$ with $\bigoplus_\rho\rho\otimes\C^{m_\rho}$. The height is the calibrated cup metric of \cite[Theorem~1.1]{OXIV} after the polarisation identification. It is $G$-invariant, so the decomposition can be made unitary. Each $P_j$ acts as $Q_{j,\rho}$ on the first factor. Passing to the endomorphism space proves the assertion on spectra. Complexification preserves the spectrum on real matrices. For a conjugacy-invariant list the weighted sum is central, and Schur's lemma gives the trace test.
\end{proof}

Concretely, take any second positive form on $V$ and let $T$ be its relative operator in the height metric. The ratio of its determinant to the height determinant on each subfield, in any common basis there, is exactly the compression determinant of $T$. Theorem~\ref{frame} therefore bounds the discrepancy of these weighted determinant ratios from the full determinant ratio. No saturation index enters this comparison.

\begin{example}\label{application-example}
For $G=S_3$ suppose only the standard plane is active. The three transposition subgroups give three lines at mutual unoriented angles $\pi/3$ with $c_j=2/3$. On one plane the averaging operator $I-\mathcal L$ fixes scalars, kills skew matrices and acts by $1/2$ on traceless symmetric matrices. Indeed for the lines at angles $0,\pm\pi/3$ the traceless parts of $P_j$ have coordinates $\frac12(\cos 2\theta_j,\sin 2\theta_j)$ in the diagonal and off-diagonal traceless basis. Their second moment gives the asserted eigenvalue. Thus $\gamma=1/2$ for every number of standard summands. In particular the three cubic subfields control the squared logarithmic distance to the commutant with coefficient $b(-d)/2$.
\end{example}

\end{document}